\def\LUTitle{Freeness and discreteness of rational matrix groups with a unipotent element}
\def\LUSubject{A trace criterion, normal subgroups and hyperbolic actions}
\def\LUDisplay{Freeness and discreteness\\of rational matrix groups\\with a unipotent element}
\def\LUNumber{I}
\def\LURunning{FREENESS}
\def\LUKeywords{parabolic generators, rational matrices, free groups, relative growth, acylindrical actions}

\documentclass[a4paper,11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[left=26mm,right=26mm,top=26mm,bottom=25mm,headheight=23pt,headsep=7mm]{geometry}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage[scaled=.94]{inconsolata}
\usepackage[final]{microtype}
\usepackage{xcolor,titlesec,booktabs,array,enumitem,fancyhdr}
\definecolor{ink}{HTML}{142F44}
\definecolor{teal}{HTML}{056B68}
\definecolor{body}{HTML}{182734}
\definecolor{slate}{HTML}{446179}
\definecolor{rulecolor}{HTML}{C5D7DA}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
  bookmarksnumbered=true,pdfdisplaydoctitle=true,
  pdfauthor={Ziheng Wang},
  pdftitle={\LUTitle},
  pdfsubject={\LUSubject},
  pdfkeywords={two parabolic matrices, Lyndon-Ullman, unipotent, continuant, Lean 4}]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\renewcommand{\headrulewidth}{.45pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulecolor}\leaders\hrule height \headrulewidth\hfill}}
\titleformat{\section}{\sffamily\bfseries\Large\color{ink}}{\textcolor{teal}{\thesection}}{.55em}{}
\titlespacing*{\section}{0pt}{15pt}{8pt}
\titleformat{\subsection}{\sffamily\bfseries\large\color{ink}}{\textcolor{teal}{\thesubsection}}{.6em}{}
\titlespacing*{\subsection}{0pt}{11pt}{5pt}
\titleformat{\paragraph}[runin]{\sffamily\bfseries\color{ink}}{}{0pt}{}[.]
\titlespacing*{\paragraph}{0pt}{7pt}{.5em}
\newtheoremstyle{lu}{8pt}{6pt}{\itshape}{}{\sffamily\bfseries\color{ink}}{.}{.55em}{}
\theoremstyle{lu}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\SL}{\mathrm{SL}_2}
\newcommand{\code}[1]{\textcolor{ink}{\texttt{#1}}}
\newcommand{\chapterline}{{\color{teal}\rule{\linewidth}{1.25pt}}\par}
\newcommand{\minorheading}[1]{\par\medskip\noindent\textsf{\textbf{\color{teal}#1}}\par\nobreak\smallskip}

\newcommand{\LUProject}{https://github.com/wingsyuyi-satori/math-research}
\newcommand{\articlefront}{%
\color{body}
\thispagestyle{empty}
\pdfbookmark[1]{Title and abstract}{title}
\noindent{\sffamily\bfseries\small\color{teal}PREPRINT \enspace 1.0.0\hfill 13 DECEMBER 2026}\par
\noindent\chapterline
\vspace{6mm}
\noindent{\raggedright\sffamily\bfseries\fontsize{25}{29}\selectfont\color{ink}\LUDisplay\par}
\vspace{4mm}
\noindent{\sffamily\bfseries\large\color{ink}Ziheng Wang\par}
\vspace{3mm}
\noindent{\sffamily\color{slate}Relations in two-parabolic groups\enspace
\textperiodcentered\enspace Paper \LUNumber\par}
\minorheading{Abstract}
\noindent\ignorespaces}
\newcommand{\articlelinks}{%
\par\medskip
\noindent{\sffamily\bfseries\small\color{ink}Keywords}\enspace
{\small\LUKeywords}\par
\minorheading{Verification and related papers}
\noindent
The \href{\LUProject/releases/tag/v1.0.0}{shared release} contains the
proof sources, verification scripts and a collected edition.
This paper can be read independently. The other papers use the same
matrix convention and some common preliminaries.

\noindent
\href{\LUProject/blob/v1.0.0/two-parabolic-groups/Statement.lean}{Lean statements}\enspace
\textperiodcentered\enspace
\href{\LUProject/blob/v1.0.0/two-parabolic-groups/VERIFICATION.md}{Reproduction instructions}\enspace
\textperiodcentered\enspace
\href{\LUProject/actions/workflows/verify.yml}{Build logs}
\vfill
\noindent{\color{rulecolor}\rule{\linewidth}{.6pt}}\par
\noindent{\small OpenAI Codex provided substantial assistance with derivation,
formalization, testing and writing. This preprint has not been peer reviewed.}
\clearpage}
\newcommand{\articlechecks}[1]{%
\par\medskip
\phantomsection
\addcontentsline{toc}{section}{Verification}
\minorheading{Verification}
\noindent #1

\noindent
See \href{\LUProject/blob/v1.0.0/two-parabolic-groups/Statement.lean}{\code{Statement.lean}}
and \href{\LUProject/blob/v1.0.0/two-parabolic-groups/Audit.lean}{\code{Audit.lean}} in the
\href{\LUProject/releases/tag/v1.0.0}{versioned project}. The project
uses Lean and mathlib 4.35.0. With Elan and Python 3.10 or later,
run the following commands from the project directory
\code{two-parabolic-groups/} in a fresh checkout.
\par\smallskip
\begingroup\small\ttfamily
\noindent lake exe cache get\par
\noindent lake build\par
\noindent lake env python verify.py -{}-kernels\par
\noindent lake env python scripts/check\_statements.py\par
\noindent python scripts/check\_examples.py\par
\endgroup
\smallskip
\noindent
The audit allows \code{propext}, \code{Classical.choice} and
\code{Quot.sound}. Its scope is determined by the formal statements.
The comparison with the cited questions and the interpretation of the
definitions remain subject to mathematical review.}
\begin{document}
\articlefront
Let \(X,Y\in\SL(\Q)\) with \(\operatorname{tr}Y=2\), and write
\(t=\operatorname{tr}X\), \(d=\operatorname{tr}(XY)-t\).
We prove that \(X,Y\) freely generate if and only if
\[
                 d\ne0,\qquad |t+nd|\ge2\quad(n\in\Z).
\]
Two adjacent terms suffice to decide the inequalities. The rational
Lyndon--Ullman theorem follows by taking \(t=2\). We give a related
test allowing either determinant sign and determine the rational
parameters in a hyperbolic deformation proposed by Yaari.

For a subgroup of \(\SL(\Q)\) containing a nonidentity unipotent,
freeness is equivalent to discreteness and absence of torsion.
Virtual freeness is equivalent to discreteness alone. Neither result
requires finite generation. If the subgroup is dense in \(\SL(\R)\),
each noncentral normal subgroup contains a finitely generated dense
subgroup that is not virtually free. Every acylindrical action of the
original group on a hyperbolic space has bounded orbits.

\minorheading{Reading guide}
\noindent Theorem~\ref{rel:tail} counts words in a fixed real box.
Theorem~\ref{pa:trace} gives the two-generator test, and
Theorem~\ref{pa:abstract} treats arbitrary rank. For the passage to
normal subgroups and actions see Theorems~\ref{ng:rational}
and~\ref{ng:no-wpd}.
\articlelinks

\section{Relative growth in a real box}\label{rel:sec}

Let \(F=F(a,b)\) be the free group, and define \(\rho_q:F\to\SL(\R)\) by
\[
  a\longmapsto A_q=\begin{pmatrix}1&0\\q&1\end{pmatrix},\qquad
  b\longmapsto B=\begin{pmatrix}1&1\\0&1\end{pmatrix}.
\]
We write \([w]_q=\rho_q(w)\), dropping the subscript when \(q\) is fixed.
For \(t\ge1\) let \(H_t=\langle a^t,b\rangle\). Define \(\nu_t(x)\)
as the smallest number of individual signed letters in a product representing
\(x\in F\) in which arbitrary factors from \(H_t\) may be inserted at no cost.
In particular \(\nu_t(x^{-1})=\nu_t(x)\) and \(\nu_t(xy)\le\nu_t(x)+\nu_t(y)\).
The predicate \(\texttt{Paid}\ t\ n\ x\) in the formalization allows idle steps
and expresses \(\nu_t(x)\le n\). We use the submultiplicative height
\(H(X)=2\max_{i,j}|X_{ij}|\).

A subgroup \(J\le F\) is commensurated if \(J\cap xJx^{-1}\) has finite
index in both \(J\) and \(xJx^{-1}\) for every \(x\in F\). Equivalently, for
each signed generator \(s\), the double coset \(JsJ\) is a finite union of
left cosets of \(J\). Indeed the left cosets in \(JxJ\) are counted by
\([J:J\cap xJx^{-1}]\), and covers for products are obtained by multiplying
representatives. Testing the inverse gives the other index.

\begin{theorem}[Relative growth]\label{rel:tail}
Suppose \(0<q<4\), \(t\ge1\) and \(J\) is a commensurated subgroup of
\(F\) containing \(H_t\). For every integer \(R\ge0\) and every sufficiently
large integer \(N\), there are more than \(2^{RN}\) distinct \(x\in J\)
with
\[
                \nu_t(x)\le N,\qquad H([x]_q)\le32 .
\]
In particular, this holds for \(J=F\). The assertion also holds for
\(-4<q<0\) by inverting the first generator and transporting \(J\).
\end{theorem}

This theorem counts elements of the abstract free group. It imposes no
algebraicity condition on the real parameter and makes no assertion that the
matrix values being counted are distinct. A transcendental \(q\) gives a
useful example where the values are distinct. A relation at such a \(q\)
would be an identity in the indeterminate. This is impossible by
specializing at \(q=4\), where the generators freely generate by
the ping-pong argument of Theorem~\ref{pa:trace}.

\subsection{Two finite families}

We adapt the counting argument of \cite{wang} by measuring cost in \(F\)
before evaluating. A table consists of reduced words of one positive length,
starting with \(a^{\pm1}\) and ending with \(b^{\pm1}\). Thus strings of
entries are reduced and the equal block lengths make the coding injective.

\begin{lemma}\label{rel:box}
For \(w\ge0\) an integer, the set \(H(X)\le2^w\) in \(\SL(\R)\)
admits a labeling with at most \(Z_w=(w+2)2^{2w+6}\) labels such that
equal labels imply \(H(Y^{-1}X)\le32\).
\end{lemma}
\begin{proof}
Choose the position \((i,j)\) of an entry of maximum modulus \(x\),
breaking ties consistently. We have \(x\ge1/\sqrt2\).
Record the position, a dyadic \(D\in[x,2x]\) of exponent in \([0,w]\),
and the interval of length \(2^{-2w}\) containing the ratio
\(X_{i'j}/X_{ij}=\lambda_X\in[-1,1]\), where \(i'\ne i\).
These data use at most \(4(w+1)2^{2w+1}\) labels. By the determinant identity,
\(|X_{i'r}-\lambda_X X_{ir}|\le2/D\) for either column \(r\).
For two equally labeled matrices every entry of \(Y^{-1}X\), up to sign,
is a cross product of a column of each. Subtracting the two slopes bounds
its modulus by \(2+2+D^2 2^{-2w}\le5\).
\end{proof}

\begin{lemma}\label{rel:tables}
There is a table \(\mathcal D\) with \(2^{c+1}\) entries of cost zero
and height at most \(2^c\), for some integer \(c>0\). For each \(r\ge1\)
there is also a table with \(2^r\) entries of height at most \(4\).
\end{lemma}
\begin{proof}
Put \(s=4t\). For \(r_i=a^t b^i\) with \(2^j\le i<2^{j+1}\) we have
\[
 H([r_i])\le 2(s+1)\,2(i+1)\le2^{s+3+j}.
\]
Choose \(J_0=2^{2(s+3)+2}\) and \(h=2(s+3)+J_0\). In the pairs
\(r_i r_{i'}\) let the two dyadic indices be \(j,J_0-j\), with
\(0\le j<J_0\). Their number is \(J_0 2^{J_0}=2^{h+2}\), and each
has height at most \(2^h\). In a string of \(m\) pairs, the positive
\(b\)-runs determine all the original indices. If \(E\) is the maximum
length of a pair, some length class has at least \(2^{(h+2)m}/(mE+1)\)
elements. For large \(m\) take \(2^{hm+1}\) of them and set \(c=hm\).

For the second table use \(P=A_q B^{-1}\) and \(Q=B^{-1}A_q\).
Their trace is \(2-q\in(-2,2)\), so \(P\) is conjugate over \(\R\) to
a rotation and \(Q\) is conjugate to \(P\). Positive powers with a
common exponent \(k\) approach the identity simultaneously, by compactness
of the rotation group, with exact returns in the periodic case. Choose
\(k\) so that every product of \(r+2\) factors chosen from \(P^k,Q^k\)
has height at most \(4\). Use the corresponding blocks
\((ab^{-1})^k,(b^{-1}a)^k\) in \(r\) free positions with the first
block fixed at both ends. No cancellation occurs, and different choices
give different words of the same length.
\end{proof}

\subsection{Amplification without denominators}

Fix \(\mathcal D,c\) as above, put \(T=8(c+1)\) and choose \(g\) so
that \(2^g\ge32\cdot2(4t+1)\). Call a table of size \(2^{Tk}\), height
at most \(2^g\) and cost at most \(n\) a \((k,n)\)-table.

\begin{lemma}\label{rel:amplify}
From any \((k,n)\)-table with \(k\ge8(g+1)\), \(n>0\), one can construct
a \((k',n')\)-table with
\[
 k'=(2(m-j)+M)k,\qquad n'=2(m-j)n,
 \qquad M\ge1,\quad m=TM,\quad 0\le j<m .
\]
\end{lemma}
\begin{proof}
Write \(\mathcal C\) for the input table, \(d,e\) for the lengths in
\(\mathcal C,\mathcal D\), and \(A=2^{Tk}\), \(P_0=2^{c+1}\) for their
sizes. Put \(l=km,\ w=mg+lc\). Label each
\((u,h)\in\mathcal C^m\times\mathcal D^l\) by the box of \([uh]\)
from Lemma~\ref{rel:box}. Cauchy--Schwarz gives at least
\((A^m P_0^l)^2/Z_w\) ordered pairs of equal label. For all sufficiently
large \(M\) this number exceeds
\[
                      A^m P_0^{2l}+md A^{2m+M+1}.
\]
Indeed the binary logarithms of the two corresponding ratios are
\(m(Tk-2g-2kc)-6-\log_2(w+2)\) and
\(m(k-2g)-Tk-6-\log_2(md(w+2))\). Both tend to infinity.

Delete all pairs \((u,h),(v,z)\) with \(u=v\), at most the first summand.
Pigeonhole the exact common prefix length \(p\) of \(u,v\) among
\(0,\ldots,md-1\). More than \(A^{2m+M+1}\) pairs survive for some fixed \(p\).
Write \(u=xu_*,\ v=xv_*\) with \(|x|=p\), and put \(j=\lfloor p/d\rfloor\).
The word
\[
                     Y=z^{-1}v_*^{-1}u_*h
\]
is reduced. The first letters of \(v_*,u_*\) differ, and the other two
junctions have opposite generator types. Both ends of \(Y\) have type \(b\).
Its height is at most \(32\). For its cost one can instead delete just the
\(j\) complete common blocks. Subadditivity bounds the result by
\(2(m-j)n\), independently of the partial block.

With \(p\) fixed, the ends of length \(le\) and the two middle pieces of
length \(md-p\) can be read off from \(Y\). The missing prefix \(x\)
has at most \(A^{j+1}\) possibilities. Hence the number of different
quotients exceeds \(A^{2m+M-j}\ge A^{2(m-j)+M}\).
Prepending \(a^t\) restores the required first letter, adds no cost and
keeps height at most \(2^g\). The lengths remain equal.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rel:tail}]
Start with \(k_0=8(g+1)\) and the second table of Lemma~\ref{rel:tables}
for \(r=Tk_0\), paying for all its letters. Lemma~\ref{rel:amplify}
multiplies \(k/n\) by at least \(1+1/(2T)\). We may therefore obtain
a table \(\mathcal C\) with cost bound \(n\ge1\), height at most \(2^g\)
and more than \(2^{Wn}\) entries for any fixed \(W\).

Choose a finite set of representatives \(U\) containing \(1\) so that
\(JsJ\subset UJ\) for the four signed letters \(s\). Every element of
cost at most \(h\) then belongs to \(U^h J\), since all free factors lie
in \(J\). Set \(W=|U|+3g+8+4R\). For \(N\ge2n\) put
\(m=\lfloor N/(2n)\rfloor\). Concatenate \(m\) entries of this table.
Color the strings by their representative in \(U^{mn}\) and their box
from Lemma~\ref{rel:box} at \(w=gm\). There are at most
\[
 |U|^{mn}(gm+2)2^{2gm+6}\le 2^{(|U|+3g+8)mn}
\]
colors. As \(2mn\le N<4mn\), a class has size greater than \(2^{RN}\).
Fix one string \(v\) in it and send every string \(u\) in that class to
\(v^{-1}u\). These elements are distinct, lie in \(J\), cost at most \(N\)
and have height at most \(32\).
\end{proof}

\subsection{Arithmetic and topological consequences}

We now recover the rational assertion for the two parabolics
of \cite{LU}, formulated as the Main Conjecture of \cite{KK}
and as Conjecture~3.9 in \cite{BF}.

\begin{corollary}[Rational specialization]\label{rel:rational}
For \(q\in\Q\setminus\{0\}\) with \(|q|<4\), the two indicated matrices
satisfy a nonempty reduced relation. Their group is not abstractly free.
\end{corollary}
\begin{proof}
Write \(|q|=s/t\) with integers \(s,t>0\), and take \(J=F\).
Each free factor has an integral value and every paid letter has
denominator dividing \(t\). Thus \(t^N[x]_q\) is integral at cost at most \(N\).
Among matrices of height at most \(32\) this permits at most
\((32t^N+1)^4\) values. Choosing \(R\) large gives two different words
with the same value, hence a nontrivial kernel element.
The two matrices do not commute when \(q\ne0\). If the group were free,
its rank would be two. A surjection from \(F\) onto it would then be
injective by the Hopf property of finitely generated free groups.
\end{proof}

\begin{corollary}\label{rel:compact}
Let \(G\) be a locally compact Hausdorff group having a compact open
subgroup, and let \(\sigma:F\to G\) be a homomorphism such that the
cyclic subgroups generated by \(\sigma(a)\) and \(\sigma(b)\) have compact
closures. For \(0<|q|<4\), if the joint image
\((\rho_q,\sigma)(F)\) is discrete in \(\SL(\R)\times G\), the joint
homomorphism has a nontrivial kernel.
\end{corollary}
\begin{proof}
The compact group \(C=\overline{\langle\sigma(b)\rangle}\) normalizes
some compact open subgroup \(K_0\). Indeed, start with any compact open
subgroup. Its normalizer is open, so its orbit under \(C\) is finite.
Intersect those conjugates. Now \(K=CK_0\) is compact open, contains
\(\sigma(b)\), and contains a positive power of \(\sigma(a)\) by compactness.
The subgroup \(J=\sigma^{-1}(K)\) is commensurated, since intersections
of compact open subgroups have finite index in each. Theorem~\ref{rel:tail}
gives infinitely many elements with joint image in a compact set. A discrete
subgroup meets a compact set in only finitely many points, proving the claim.
\end{proof}

In fact any fixed neighborhood of the real identity can replace the box in
Theorem~\ref{rel:tail} in the paper argument. Partition the compact height
box into finitely many sets whose pairwise quotients lie in the neighborhood.
Apply the theorem at cost \(\lfloor N/2\rfloor\) with rate \(3R+3\), take
the largest class and translate by the inverse of a member.
\section{A trace criterion with one parabolic generator}\label{pa:sec}

A single parabolic generator suffices for a complete rational test.
We first give the statement for determinant one, where the input
consists of two rational traces and the trace of the product.
Write \(U(s)=\left(\begin{smallmatrix}1&s\\0&1\end{smallmatrix}\right)\)
and \(L(s)=\left(\begin{smallmatrix}1&0\\s&1\end{smallmatrix}\right)\).
A pair is called free if it freely generates a free group of rank two.

\begin{theorem}[One parabolic]\label{pa:trace}
Let \(X,Y\in\SL(\Q)\) with \(\operatorname{tr}Y=2\), and put
\[
         t=\operatorname{tr} X,\qquad
         d=\operatorname{tr}(XY)-\operatorname{tr}X.
\]
Then the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item The pair \(X,Y\) is free.
\item \(d\ne0\) and \(|t+nd|\ge2\) for every \(n\in\Z\).
\item \(D=|d|>0\) and, writing \(n_0=\lceil(2-t)/D\rceil\),
\[
                       2\le t+n_0D\le D-2 .
\]
\end{enumerate}
In fact \(\operatorname{tr}(XY^n)=t+nd\). For \(d\ne0\) failure of
the test gives a group that is not abstractly free.
\end{theorem}

For \(X=L(q)\), \(Y=U(1)\) we have \(t=2\), \(d=q\).
Thus the test reduces to \(|q|\ge4\).
It also gives the rational classification for the family in
\cite[Section 4, question (3)]{yaari}.
\begin{corollary}\label{pa:yaari}
If \(\lambda\in\Q\), then
\[
 A'_\lambda=\begin{pmatrix}1+2\lambda&2\\ \lambda&1\end{pmatrix},
 \qquad B_2=\begin{pmatrix}1&0\\2&1\end{pmatrix}
\]
freely generate precisely when \(\lambda\in 2\Z\).
\end{corollary}
\begin{proof}
The trace and step are \(2+2\lambda\) and \(4\), so (iii)
requires that some term of the progression be exactly \(2\).
\end{proof}

\subsection{The obstruction from an elliptic element}

The free part of the test will follow from disjoint intervals,
a special case of the classical free and discrete region for a
three-holed sphere \cite[Theorem 4.1.1]{goldmantrace}.
The direction using the rational result is the exclusion of
infinite-order elliptic elements in the presence of a parabolic.

\begin{lemma}\label{pa:ell}
A subgroup of \(\mathrm{PGL}_2(\Q)\) containing both a nonidentity
parabolic and an orientation-preserving elliptic element cannot be free.
\end{lemma}
\begin{proof}
A nonidentity element of finite order gives the conclusion immediately.
Otherwise choose rational coordinates so the parabolic is \(U(s)\),
where \(s\in\Q^\times\). Use a real determinant-one lift \(E\)
of the elliptic element. There are positive powers approaching \(I\),
by conjugating to rotations and using compactness. If
\(E^j=\left(\begin{smallmatrix}a&b\\c&e\end{smallmatrix}\right)\),
then \(c\ne0\), since an infinite-order elliptic power has no real
fixed point. Moreover \(c^2\in\Q\), since \(E^j\) is a rational
matrix divided by the square root of its determinant. We have
\[
 E^j U(s) E^{-j} =
   \begin{pmatrix}1-acs&a^2s\\-c^2s&1+acs\end{pmatrix}.
\]
In the basis with columns \((sc,0)^{\mathsf T},(a,c)^{\mathsf T}\),
this matrix and \(U(s)\) become \(L(-(sc)^2)\) and \(U(1)\).
Choose a return with \(0<|sc|<2\). By
Corollary~\ref{rel:rational} the pair has a relation. Its projective
image is noncommutative because the two parabolics have distinct
fixed points. The Hopf property therefore excludes abstract freeness
for this subgroup as well. A subgroup of a free group would be free.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{pa:trace}]
Since \((Y-I)^2=0\), we have \(Y^n=I+n(Y-I)\) for every integer
\(n\), proving the progression formula. It suffices to test
projective freeness. Indeed a nontrivial word evaluating to a scalar
has a nontrivial commutator in the abstract free group with at least
one generator, since the center is trivial. This commutator gives a
linear relation.

If \(Y=I\) the conclusion is immediate. Otherwise choose coordinates
with \(Y=U(s)\), \(s\ne0\). Then \(d=sX_{21}\). For \(d=0\)
the pair is triangular and generates a solvable group.
For \(d\ne0\) the matrices do not commute, even projectively, since
\(X\) moves the unique fixed point of \(Y\). Whenever an entry of
the progression lies in \((-2,2)\), use Lemma~\ref{pa:ell}.
Thus (i) implies (ii). Replacing \(Y\) by \(Y^{-1}\) if necessary
makes the step \(D>0\). The entry \(t+n_0D\) is the first at least
\(2\). Its predecessor must be at most \(-2\), which proves the
equivalence with (iii).

For sufficiency we give an explicit normalization. Choose a nonzero
vector \(v\) fixed by \(Y\). The vectors \(v,Xv-tv\) form a basis,
since \(d\ne0\). In that basis the two matrices are
\[
         S(t)=\begin{pmatrix}t&-1\\1&0\end{pmatrix},
                       \qquad U(D),
\]
by Cayley--Hamilton and the trace formula. Replace the first
generator by \(Y^{n_0}X\), an invertible change of free generators.
It has the same form with parameter \(T=t+n_0D\).
On the real projective line the new generators act as \(z\mapsto
T-1/z\) and \(z\mapsto z+D\). Assign the four open intervals
\[
 (T-1,T+1),\quad (-1,1),\quad (T+1,\infty),\quad (-\infty,-1)
\]
in order to the first generator, its inverse, the second generator
and its inverse. They are disjoint by (iii). Each letter takes every
interval other than that assigned to its inverse into its own.
For a reduced nonempty word, start in an interval different from the
one for its first letter and the one for the inverse of its last
letter. The word moves the point. This proves (i), including equality
at either end of the strip. The claim about abstract freeness for
\(d\ne0\) follows from noncommutation and the Hopf property.
\end{proof}

The same proof applies when \(X,Y\in\SL(\C)\),
\(\operatorname{tr}Y=2\) and \(t,d\) are rational. Indeed, in the
transverse case the normalized pair itself has rational entries.
In the Lean proof the small-return step uses a rational grid on
the ellipse \(u^2-tuv+v^2=1\) for \(|t|<2\), applied to the first
columns of powers of \(S(t)\). The determinant of two nearby columns
is the lower left entry of a positive power. A zero determinant
causes no problem because the two conjugate shears then commute.

\subsection{Either sign of the determinant}

For a matrix of negative determinant one can still decide freeness
with rational operations, but the relevant elliptic element may now be
a product of two orientation-reversing elements.

\begin{theorem}\label{pa:gl}
Let \(A,B\in\mathrm{GL}_2(\Q)\), with \(B\) projectively parabolic.
Set \(Y=2B/\operatorname{tr} B\) and put
\[
 T=\operatorname{tr}A,\quad
 H=|\operatorname{tr}(AY)-T|,\quad
 R=T-H\lfloor T/H\rfloor\quad(H>0).
\]
For \(H=0\) there is a relation. Otherwise \(0\le R<H\).
The pair is free, equivalently projectively free, precisely under
the following condition.
\[
\begin{array}{ll}
       \det A>0 & \min(R,H-R)^2\ge4\det A,\\
       \det A<0 & R(H-R)\ge4|\det A|.
\end{array}
\]
\end{theorem}
\begin{proof}
The reduction to projective freeness and the case \(H=0\)
are as above. Put \(s=\sqrt{|\det A|}\) and \(\epsilon=\operatorname{sgn}(\det A)\).
Use \(X=A/s\), invert \(Y\) to make the step positive as needed
and take the basis \(v,Xv-(T/s)v\). The new second generator is
\(U(D)\), \(D=H/s\). By a left multiplication by a power of it,
make the first generator
\[
           V(t)=\begin{pmatrix}t&-\epsilon\\1&0\end{pmatrix},
                    \qquad t=R/s\in[0,D).
\]
For \(\epsilon=1\) the two terms bracketing zero are
\(t,t-D\), and the previous proof applies. In using
Lemma~\ref{pa:ell} take the elliptic word in the original rational
projective group, before the real change of basis.

For \(\epsilon=-1\) the case \(t=0\) gives an involution.
If \(0<t(D-t)<4\), then \(V(t)V(t-D)\) has determinant one
and trace \(2-t(D-t)\), so the same lemma applies.
Finally suppose \(t(D-t)\ge4\). Put \(u=2/t,\ v=t/2\), so
\(v+1/u=t\) and \(u+1/v\le D-t\). The matrix \(V(t)\) acts by \(z\mapsto t+1/z\).
Take
\[
             I_-=(-u,v),\qquad I_+=(t-1/u,t+1/v).
\]
The map \(V(t)\) takes the exterior of the closed interval
\(\overline{I_-}\) into \(I_+\), and its inverse takes the exterior
of \(\overline{I_+}\) into \(I_-\). The other two intervals are
\((t+1/v,\infty)\) and \((-\infty,-u)\) for \(U(D)\) and
\(U(-D)\). The two displayed conditions on \(u,v\) give the four
interval inclusions as before, proving freeness.
\end{proof}

For example the pairs
\[
        \left(\begin{pmatrix}1&1\\1&0\end{pmatrix},U(D)\right)
\]
with positive integral \(D\) are free exactly for \(D\ge5\).
The program \texttt{scripts/parabolic.py} implements the trace test
with rational arithmetic.
\subsection{Discreteness and density with rational input}\label{pa:disc}

The general geometric classification of two-generator groups with
a parabolic generator and real parameters is due to earlier work.
See Klimenko and Kopteva \cite[Section 4, especially Theorems 4.4,
4.8 and 4.9]{klimenko}. Their parameters for the normal forms above
are \(\beta=\epsilon t^2-4\), \(\gamma=\epsilon D^2\), where
\(t=R/s\). For negative determinant multiply the normalized
representative by \(i\) to work in \(\mathrm{PSL}_2(\C)\).
We give a direct rational specialization. It distinguishes the
geometric discreteness test from the issue of abstract freeness
in a nondiscrete image, which is where the rational relation
theorem enters.

\begin{theorem}[Projective closure test]\label{pa:closure}
Take the hypotheses and notation of Theorem~\ref{pa:gl} and
suppose \(H>0\). Set
\[
  \mathcal D=\{0,1,2,3\}\cup[4,\infty),\qquad
  v=\frac{R^2}{|\det A|},\quad w=\frac{(H-R)^2}{|\det A|},
  \qquad \delta=\frac{R(H-R)}{|\det A|}.
\]
The projective group is discrete precisely in the following cases.
\[
\begin{array}{ll}
\toprule
\text{Input}&\text{Test}\\
\midrule
\det A>0& v,w\in\mathcal D\\
\det A<0,\ R=0& w\in\mathcal D\\
\det A<0,\ R>0& \delta\in\{2,3\}\cup[4,\infty)
                          \ \text{or}\ v=w=1\\
\bottomrule
\end{array}
\]
Otherwise it is dense in \(\mathrm{PSL}_2(\R)\) for positive
determinant and in \(\mathrm{PGL}_2(\R)\) for negative determinant.
For \(A\in\SL(\Q)\), the first test says simply that each of the
two traces bracketing zero lies outside \((-2,2)\) or is integral.
\end{theorem}

\begin{proof}
An elliptic element of determinant one whose squared trace is
rational has finite projective order precisely when its squared
trace belongs to \(\{0,1,2,3\}\). Indeed the eigenvalues of a
finite-order lift are roots of unity, making the squared trace a
rational algebraic integer. The four values give orders \(2,3,4,6\)
by the cosine formula.

An infinite-order elliptic element and a nonidentity parabolic
generate a dense subgroup of \(\mathrm{PSL}_2(\R)\). To see this,
put the closure of the rotations in standard position and rotate
the fixed point of the parabolic to infinity. The closure contains
\(\mathrm{SO}(2)\) and \(U(c)\) for some \(c\ne0\).
The three one-parameter groups obtained by conjugating the rotations
by \(U(h)\), \(h=0,c,-c\), have tangent vectors
\[
               \begin{pmatrix}h&-1-h^2\\1&-h\end{pmatrix}.
\]
They span the trace-zero matrices. The inverse function theorem
applied to their product gives an open neighborhood of the identity.
Connectedness proves the assertion. Adding any element of negative
determinant gives density in the full projective group.

We will also use the discreteness part of ping-pong.
For the four intervals in the two free cases above, a sequence of
nonempty reduced words cannot approach the identity. Pass to a
subsequence with fixed first and last letters and test on an
interior point of a third interval. The same conclusion holds for
two cyclic factors acting on two disjoint open sets if every
nonidentity element of either factor sends the other set into its
own, and one factor is infinite cyclic. A reduced product beginning
and ending in the same factor moves an interior point of the other
set away from itself. For opposite end factors, pass to a subsequence
and invert if necessary so the infinite factor comes first. Conjugate
by one of its first two positive powers that avoids initial cancellation
on an infinite subsequence. This reduces to the preceding case.
The same argument rules out nonempty reduced products acting trivially.

\emph{Positive determinant.}
Use \(S(t),U(D)\) from Theorem~\ref{pa:gl} and write \(u=D-t\).
Both \(S(t)\) and \(S(-u)\) belong to the group.
Any failure of the two tests therefore gives an infinite-order
elliptic. If \(t,u\ge2\), use the four free intervals.
If \(t,u<2\) and both pass, the nonzero members of \(\{t,u\}\)
are all equal to a single \(a\in\{1,\sqrt2,\sqrt3\}\).
Indeed \(t/u\) is rational and no ratio of distinct entries of
this three-element set is rational. The group lies in
\(\langle S(0),U(a)\rangle\). The subgroup of the latter group generated by
\(U(a)\) and \(S(0)U(a)S(0)^{-1}=L(-a)\) has projective index
at most two and is conjugate to \(\langle U(1),L(-a^2)\rangle\).
This is discrete by integrality.

It remains to consider one elliptic entry, say
\(c=2\cos(\pi/e)\) with \(e\in\{2,3,4,6\}\), with \(D\ge2+c\).
We can take \(S(c)\) as first generator, since reflection in zero
takes \(S(-c)\) to \(S(c)\) projectively and reverses the translation.
Put \(p_j=\sin(j\pi/e)/\sin(\pi/e)\). For \(1\le j<e\),
\[
 S(c)^j z=\frac{p_{j+1}}{p_j}
           -\frac{1}{p_j^2(z-p_{j-1}/p_j)} .
\]
Here \(p_j\ge1\), and the two adjacent ratios lie in \([0,c]\)
by positivity and the recurrence \(p_{j-1}+p_{j+1}=cp_j\).
Thus all nonidentity powers take the exterior of
\([-1,c+1]\) inside \((-1,c+1)\), and every nonzero translation
power acts in the other direction. This proves discreteness.

\emph{Negative determinant.}
Use \(V(t),U(D)\). If \(t=0\), then \(V(0)\) is an involution.
The orientation-preserving subgroup is generated by \(U(D),L(D)\).
After scaling this is the two-shear group with parameter \(D^2=w\).
The positive test just proved gives exactly \(w\in\mathcal D\):
for \(0<w<4\) the trace progression \(2+n w\) includes \(2-w\) in
\((-2,2)\), which has to be integral. Conversely integral \(w\)
gives integral matrices.

For \(t>0\), put \(u=D-t>0\). The free case is \(\delta=tu\ge4\).
Otherwise \(g=V(-u)V(t)\) is elliptic of rational trace \(2-\delta\).
If this is nonintegral the group is dense. For \(\delta=1\)
the two products \(V(-u)V(t+D)\) and \(V(t)V(-u-D)\)
have traces \(-u^2\) and \(-t^2\), respectively. Unless \(u=t=1\)
one trace has absolute value strictly between zero and one, giving
density again. When \(u=t=1\) the matrices are integral of
determinant \(\pm1\).

Finally let \(\delta=2\) or \(3\). The same group is generated by
\(V(t)\) and \(g\), since \(V(-u)=U(-D)V(t)\).
Set \(I=(-1/t,\infty)\), \(J=(-\infty,-1/t)\). We have
\[
          g z=\frac{1-\delta}{t}
                       -\frac{1}{t^2(z+1/t)} .
\]
Thus \(g(I)=(-\infty,(1-\delta)/t)\subseteq J\).
When \(\delta=3\), also \(g^2(I)=(-2/t,-1/t)\).
These are all the nonidentity powers of \(g\) projectively.
The map \(V(t)\) sends \(J\) to the positive half-line and preserves
that half-line in the forward direction. Its inverse sends \(J\)
into \((-1/t,0)\) and preserves this interval in the forward direction.
The two-factor argument proves discreteness.
\end{proof}

For the rational deformation of Corollary~\ref{pa:yaari} this
determines the whole projective closure. The step is \(4\), so
the group is discrete exactly for \(\lambda\in\frac12\Z\), with
freeness exactly for \(\lambda\in2\Z\).
For \(H=0\) and a nonidentity projective parabolic one can use
rational affine coordinates. The maps become \(z\mapsto z+1\)
and \(z\mapsto a z+b\) with \(a,b\in\Q\), \(a\ne0\).
If \(|a|\ne1\) the conjugate translations approach the identity
in one direction. For \(a=\pm1\) the translation subgroup is
discrete and has index at most two.

\subsection{One parabolic in a group of arbitrary rank}\label{pa:groups}

We can remove finite generation. Fix a nonidentity parabolic \(P\)
in a subgroup \(\Gamma\le\mathrm{PGL}_2(\R)\). For \(g\in\Gamma\)
define
\[
               j_P(g)=\operatorname{tr}[P,g]-2,
\]
using any matrix representatives before taking the commutator.
The scalar factors cancel. Suppose
\begin{equation}\label{pa:field}
                         j_P(g)\in\Q\qquad(g\in\Gamma).
\end{equation}
In particular this holds for every subgroup of \(\mathrm{PGL}_2(\Q)\).

\begin{theorem}\label{pa:abstract}
Under \eqref{pa:field} the following equivalences hold.
\begin{align*}
 \Gamma\text{ is free}
     &\quad\Longleftrightarrow\quad
       \Gamma\text{ is discrete and torsion-free},\\
 \Gamma\text{ is virtually free}
     &\quad\Longleftrightarrow\quad
       \Gamma\text{ is discrete}.
\end{align*}
In the discrete case there is a free subgroup of index at most \(24\),
or at most \(12\) for a group preserving orientation.
In the free case, for every \(g\in\Gamma\),
\[
                     j_P(g)=0\qquad\text{or}\qquad |j_P(g)|\ge16.
\]
The constant \(16\) is attained. If some element moves the fixed
point of \(P\), the gap and torsion-freeness together also imply
freeness.
\end{theorem}

\begin{proof}
Use real coordinates with \(P=U(1)\). For a matrix representative
\(G\) of \(g\), set \(c=G_{21}\). Direct computation gives
\begin{equation}\label{pa:j}
 j_P(g)=c^2/\det G,\qquad
 j_P(g^2)=j_P(g)\,(\operatorname{tr}G)^2/\det G .
\end{equation}
If \(c\ne0\), apply the second identity also to \(gP\).
Since \(\operatorname{tr}(GP)=\operatorname{tr}G+c\),
both \(\operatorname{tr}G/c\) and \(\det G/c^2\) are rational.
The pair \(g,P\) is simultaneously conjugate to a rational
projective pair. In fact conjugate \(G/c\) by \(U(G_{22}/c)\)
to obtain a matrix with bottom row \((1,0)\). Its first row is
determined by its rational trace and determinant.

If \(\Gamma\) is abstractly free, a pair \(g,P\) with \(c\ne0\)
generates a nonabelian free group on this pair. Theorem~\ref{pa:gl}
applies. For positive determinant it requires \(D\ge4\), and for
negative determinant it requires \(D^2/4\ge t(D-t)\ge4\).
Here \(D^2=|j_P(g)|\), proving the gap. At \(P=U(1),\,G=L(4)\)
the free pair realizes equality.

The gap gives a neighborhood of the identity in \(\Gamma\) fixing
infinity. If some \(g\) moves infinity, the orbit of infinity
contains at least three points, by translation with \(P\).
Intersect three conjugate neighborhoods. Every element in the
intersection fixes three points and is therefore the identity.
If the whole group fixes infinity it is solvable, so in the free
case it must be cyclic. A cyclic group containing a nonidentity
parabolic is discrete. This proves discreteness in both cases.
For a virtually free group take a finite-index free subgroup. It
contains \(P^n\) for some \(n>0\), and
\(j_{P^n}(g)=n^2j_P(g)\) by \eqref{pa:j}. It is discrete by the
argument just given, and so is its finite extension.

Conversely a discrete torsion-free subgroup acts freely and properly
on the hyperbolic plane, allowing orientation-reversing isometries.
The quotient is a noncompact surface. Indeed a parabolic has
infimum displacement zero without a fixed point in the plane.
For a compact quotient one could move a sequence of points realizing
this infimum into a fixed compact set. Only finitely many conjugates
of the parabolic can move a point of that set by at most one, by
properness. Passing to a subsequence would produce a conjugate fixing
a point, which is impossible. The same noncompactness argument works
when there is torsion. In the torsion-free case the fundamental group
is \(\Gamma\) and is free by Johansson's theorem
\cite[Corollary 0.3]{putman}.

It remains to bound the index in the presence of torsion. Pass to
\(\Gamma^+=\Gamma\cap\mathrm{PSL}_2(\R)\) of index at most two.
Every nonidentity elliptic has \(c\ne0\). By \eqref{pa:j} its
squared trace after normalization is rational, so its projective
order divides \(12\). Let \(S\) be the underlying noncompact surface
of \(\Gamma^+\backslash\mathbb H^2\), and let \(B\) be its locally
finite set of cone points. The stabilizer order \(e_b\) at \(b\in B\)
divides \(12\), since finite groups of rotations about a point
are cyclic.

For the usual cyclic free product description of noncompact
orbifold groups see \cite[Lemma 3.2.8]{bll}. Here is a direct
homological argument that also allows infinitely many cone points.
Small meridians \(\mu_b\)
about the points of \(B\) form a basis of the first term in the
exact sequence with integral coefficients
\[
 0\longrightarrow\bigoplus_{b\in B}\Z[\mu_b]
 \longrightarrow H_1(S\setminus B)
 \longrightarrow H_1(S)\longrightarrow0 .
\]
Indeed use excision for disjoint disks and the homology sequence
of the pair, with \(H_2(S)=0\) by noncompactness.
The sequence splits since \(H_1(S)\) is free abelian by
Johansson's theorem. Thus there is a homomorphism to \(\Z/12\Z\)
on \(H_1(S\setminus B)\) sending \([\mu_b]\) to \(12/e_b\).
The covering with all cone-point lifts deleted gives a surjection
\(\pi_1(S\setminus B)\to\Gamma^+\) with kernel normally generated by
the \(\mu_b^{e_b}\). Indeed the punctured plane upstairs has
fundamental group normally generated by loops around the deleted
lifts, and each such loop covers a meridian \(e_b\) times.
Consequently the homomorphism descends to \(\Gamma^+\) and is
injective on each point stabilizer. Its kernel is torsion-free,
has index at most \(12\), and contains \(P^{12}\).
The preceding surface argument makes this kernel free, as required.
\end{proof}

\begin{corollary}\label{pa:coordinates}
If some element moves the fixed point of \(P\), condition
\eqref{pa:field} is equivalent to a simultaneous real conjugation
of the whole projective group into \(\mathrm{PGL}_2(\Q)\).
For any subgroup of \(\SL(\Q)\) containing a nonidentity unipotent,
abstract freeness is equivalent to discreteness and torsion-freeness,
and virtual freeness to discreteness. In the discrete case a free
subgroup of index at most \(12\) suffices.
\end{corollary}
\begin{proof}
The reverse direction of the first assertion follows by invariance
of \(j\). For the forward direction choose a transverse element
\(h\) and normalize it, keeping \(P=U(1)\), to
\(H=\left(\begin{smallmatrix}a&b\\1&0\end{smallmatrix}\right)\)
with \(a,b\in\Q\) as in the proof of Theorem~\ref{pa:abstract}.
For any other transverse element take a representative \(G\)
with bottom row \((1,z)\). Its trace and determinant are rational.
The bottom left entries of \(GH\) and \(GPH\) are \(a+z\) and
\(a+z+1\). Their squares are rational by \eqref{pa:j}, so \(z\)
is rational, and the trace and determinant give the other entries.
For an element fixing infinity, multiply on the right by \(h\)
to make it transverse. This gives the common field of definition.

For the special linear assertion, projection has kernel contained
in \(\{\pm I\}\) and preserves discreteness in both directions.
A torsion-free subgroup projects injectively. The same is true for
a free subgroup of finite index if one exists. Conversely the
projective image of a discrete subgroup has elliptic orders only
\(2,3\), since the lifts have rational trace. Use \(6\) in place
of \(12\) in the meridian construction. Lift a free basis of the
resulting subgroup. Its lifts generate a free subgroup of index at
most \(2\cdot6\) in the original group.
\end{proof}

The rational hypothesis interacts with abstract freeness in an
essential way. A transcendental \(0<q<4\) gives a free group
\(\langle U(1),L(q)\rangle\) by polynomial specialization at \(4\).
The elliptic \(L(q)U(-1)\) has transcendental trace and hence
infinite order. The group is dense by the rotation argument above.

\subsection{Least free index and sharpness}\label{pa:sharp}
For each of the discrete groups with a parabolic in
Theorem~\ref{pa:abstract} and Corollary~\ref{pa:coordinates},
the least index of a free subgroup is
\[
                 M=\operatorname{lcm}_{F\le\Gamma,\ |F|<\infty}|F| .
\]
In the orientation-preserving projective case one can even take a
normal subgroup, replacing \(12\) by \(\operatorname{lcm}_b e_b\)
in the meridian construction, with the empty least common multiple
taken to be one.

For completeness the general index formula is an application of
the structure theorem for virtually free groups
\cite{scott,msp}. A finite subgroup acts freely on the cosets of
any free subgroup. Hence \(M\) divides every finite free index and
is finite here. Express the group as the fundamental group of a
graph of finite groups. Let each vertex group act freely on
\(M\) letters by copies of its regular action. The two restrictions
at any edge are conjugate, being free actions of the same finite
group on the same number of letters. Choose a rooted spanning tree
and conjugate the vertex actions successively along it to identify
these restrictions. Assign an intertwining permutation to each
remaining stable letter. This defines an action of \(\Gamma\).
Every finite subgroup fixes a vertex of the Bass--Serre tree, so it
acts freely on the letters. Every orbit therefore has size a multiple
of \(M\). The action is transitive, and a point stabilizer is
torsion-free and hence free by the preceding results.

\begin{proposition}\label{pa:optimal}
The three uniform upper bounds \(24,12,12\), respectively for
projective groups, orientation-preserving projective groups, and
special linear groups, are attained over \(\Q\).
\end{proposition}
\begin{proof}
For \(r=2,3\), put
\[
 F_r=\begin{pmatrix}r/2&r^2/4-r\\1&r/2\end{pmatrix},
 \qquad T=U(10),\qquad J(z)=-z .
\]
The matrix \(F_r\) represents \(S(\sqrt r)\) conjugated by
\(z\mapsto\sqrt r\,z-r/2\) and has projective order \(4\) or \(6\).
All its nonidentity powers send the exterior of \([-4,4]\)
into \((-4,4)\), by the single-elliptic calculation in
Theorem~\ref{pa:closure} and \(r/2+\sqrt r<4\).

For \(n\in\Z\) use \(r=2\) at even \(n\) and \(r=3\) at odd \(n\),
and put \(C_n=T^n F_r T^{-n}\).
Take \(\Gamma=\langle C_0,C_1,T^2,J\rangle\).
As \(JC_nJ=C_{-n}^{-1}\) and \(T^2\) shifts the subscript by two,
every element has the form \(W T^{2k}J^\epsilon\), where \(W\) is a
product of nonidentity powers of \(C_n\) with distinct consecutive
indices. The point \(20k\pm5\) is outside every interval
\([10n-4,10n+4]\). For \(W\) nonempty, the image of \(5\) is
inside one such interval and hence at least one unit away from
\(5\). The same separation holds for a nonidentity tail alone.
Thus \(\Gamma\) is discrete. It contains the dihedral groups
\(\langle C_0,J\rangle\) and \(\langle C_1,T^2J\rangle\) of orders
\(8,12\), forcing index at least \(24\). The orientation-preserving
part contains the two cyclic groups of orders \(4,6\), forcing
index at least \(12\). Finally \(\SL(\Z)\) contains \(S(0),S(1)\)
of linear orders \(4,6\), attaining the third bound.
\end{proof}
\section{Normal subgroups and a dense real projection}\label{ng:normal}

Write
\[
 U(x)=\begin{pmatrix}1&x\\0&1\end{pmatrix},
 \qquad
 L(x)=\begin{pmatrix}1&0\\x&1\end{pmatrix},
 \qquad
 \Gamma_q=\langle U(1),L(q)\rangle .
\]
A group is virtually free if it has a free subgroup of finite index.

\begin{theorem}\label{ng:rational}
Let \(\Gamma\leq\SL(\Q)\) be dense in \(\SL(\R)\) and contain a
nonidentity unipotent element. Every normal subgroup of \(\Gamma\) not contained
in \(\{\pm I\}\) contains a finitely generated subgroup that is dense
in \(\SL(\R)\) and is not virtually free. In particular, no such normal subgroup
is locally free.

This applies to \(\Gamma_q\) for every
\(q\in\Q\setminus\Z\) with \(|q|<4\).
\end{theorem}

Inside the normal subgroup we construct a finite family of integral
elements and an element with infinite-order elliptic real projection.
Under a freeness assumption the latter element
produces arbitrarily many words of uniformly bounded real norm.
We use the integral family to increase their number until it violates
discreteness. To control cancellations we must work in an arbitrary
free basis.

\subsection{A counting obstruction to virtual freeness}

Let \(S\) be \(\mathrm{PSL}_2(\R)\) or \(\SL(\R)\), and let \(G\) be a
locally compact Hausdorff group with a compact open subgroup \(V\).
Fix a discrete subgroup \(\Lambda\leq S\times G\) with projections \(p\)
and \(p_f\). We write \(\|\gamma\|\) for the Euclidean operator norm of a
determinant-one representative of \(p(\gamma)\). This is independent
of the choice of sign, is submultiplicative and is unchanged under
inversion. Call \(\gamma\) integral if \(p_f(\gamma)\in V\).
For a finite set \(\mathcal D\), write \(\mathcal D^j\) for the set of
all products of exactly \(j\) members of \(\mathcal D\).

\begin{lemma}\label{ng:table}
Suppose \(E\in\Lambda\) has real projection an infinite-order elliptic
element. Let \(\mathcal D_0\subset\Lambda\) be a finite set of integral
elements. Suppose there are numbers \(P_0,R_0\) with
\[
 P_0=|\mathcal D_0|>R_0>1,\qquad
 \|d\|\leq R_0\quad(d\in\mathcal D_0),\qquad
 |\mathcal D_0^j|=P_0^j\quad(j\geq1).
\]
Then \(\langle E,\mathcal D_0\rangle\) is not virtually free.
\end{lemma}

\begin{proof}
Suppose \(F=\langle E,\mathcal D_0\rangle\) is virtually free.
Passing to the core of a finite-index free subgroup gives a normal
free subgroup \(F_0\) of finite index. Some positive power of \(E\) belongs
to \(F_0\) and still has infinite-order elliptic real projection. For
each \(j\), at least \(P_0^j/[F:F_0]\) products in \(\mathcal D_0^j\) lie
in one coset modulo \(F_0\). Append to all of them the same word in
\(\mathcal D_0\) to put them in \(F_0\). The appended word may be empty
and its length is uniformly bounded in \(j\), since in a finite group
the monoid generated by a set is a subgroup. The corrected products
all have the same number of original factors. Thus their products of
each fixed length are still distinct as the choices of factors vary.
Their norms are at most a constant times \(R_0^j\). For large \(j\) this
gives a new set satisfying the hypotheses in the free group \(F_0\).
By the subgroup theorem for free groups we may therefore assume,
after replacing \(E,\mathcal D_0\), that \(F\) itself is free.

\smallskip
\noindent\emph{An upper bound from discreteness.}
Say that an element has cost at most \(n\) if it is a product of
integral elements and at most \(n\) occurrences of \(E^{\pm1}\).
Costs add as upper bounds under multiplication and are unchanged by
inversion. There is a constant \(D\geq2\) such that for every fixed \(K\)
\begin{equation}\label{ng:capacity}
 \#\{\gamma\in\Lambda:\|\gamma\|\leq K,\ %
               \gamma\text{ has cost at most }n\}=O_K(D^n).
\end{equation}
Indeed,
\[
 X=V\cup Vp_f(E)V\cup Vp_f(E)^{-1}V
\]
is compact, hence a union of at most \(D\) left cosets of \(V\) for
some \(D\). Since \(VX=X\), the set \(X^n\) is a union of at most \(D^n\)
such cosets for \(n\geq1\). For \(n=0\) use \(V\) itself. For a fixed
coset choose one of the elements \(\gamma\) being counted above it.
Every other such element \(\gamma'\) satisfies
\(\|\gamma^{-1}\gamma'\|\leq K^2\) and
\(p_f(\gamma^{-1}\gamma')\in V\). The bound on the number of
possibilities is uniform in the coset, since the intersection of
\(\Lambda\) with this compact set is finite.

\smallskip
\noindent\emph{Choosing the ends of reduced words.}
Put \(D_0=\langle\mathcal D_0\rangle\). It is nonabelian by the
assumption on products of length two. Take any free basis of \(F\)
and let \(F\) act by left translation on the corresponding Cayley
tree. Choose noncommuting elements \(d,e\) of \(D_0\) with axes \(A,B\).
The setwise stabilizer of a line in this free action acts faithfully
by translations, since a reflection would fix a vertex or invert
an edge. In particular the axes are distinct. They cannot share a ray.
Otherwise suitable nonzero powers of \(d,e\) would translate far along
the ray in the same direction by the same distance. The powers would
agree at a vertex and hence coincide, forcing the axes to agree.

If \(A\) and \(B\) are disjoint take \(o\) to be the endpoint on \(A\) of
their common perpendicular. Otherwise take \(o\) to be an endpoint
of \(A\cap B\). Encode \(g\) by the edge labels along \([o,go]\).
This amounts to conjugating the free basis and does not change
any group element, norm or cost. The word for \(d\) is cyclically
reduced. Write its first and last letters as \(\alpha,\beta\).
Thus \(\alpha\ne\beta^{-1}\).

There is an element \(z\in D_0\) whose first and last letters are
\(\zeta,\zeta^{-1}\) with \(\zeta\notin\{\alpha,\beta^{-1}\}\).
When \(A\) and \(B\) are disjoint, take \(z=e\). Both paths from \(o\) to
\(e^{\pm1}o\) start towards \(B\). In the other case, replace \(e\) by its
inverse if necessary so that its positive direction on \(B\) leaves
\(A\cap B\) at \(o\). The projection of \(A\) onto \(B\) is the finite
segment \(A\cap B\). For large \(i\), the projection of \(e^iA\) lies
strictly beyond \(o\) in this direction. Thus all of \(e^iA\) lies in
one branch at \(o\) disjoint from \(A\). Take \(z=e^i d e^{-i}\).
Both paths from \(o\) to \(z^{\pm1}o\) pass through the projection
of \(o\) onto the axis \(e^iA\), so their common first edge has
the required direction.

For any nonempty reduced word we may now prepend \(d\) or \(dz\) and
append \(d\) or \(zd\) without cancellation at either end. Indeed, the
two possible last letters on the left are distinct, as are the
possible first letters on the right. The resulting word begins
with \(\alpha\) and ends with \(\beta\). All four auxiliary words are
integral. For any finite collection we can keep the same choices on
a subcollection of at least one quarter the size.

\smallskip
\noindent\emph{Two sets of equal-length words.}
No positive word in \(\mathcal D_0\) represents the identity. If one did,
putting a letter different from its first factor on the left or on
the right would contradict injectivity at that length. The words in
\(\mathcal D_0^j\) have reduced lengths \(O(j)\). Group them by length
and the two choices just made. After adjoining the fixed auxiliary
words, the largest class has size at least a positive constant times
\(P_0^j/j\), and norm bounded by a constant times \(R_0^j\). Fixing \(j\)
sufficiently large gives an integral set \(\mathcal D\) of words of
one length \(e_0\), all with ends \(\alpha,\beta\), such that
\[
 P=|\mathcal D|>R>1,\qquad \|h\|\leq R\quad(h\in\mathcal D).
\]

Choose \(w\in D_0\) not commuting with \(E\). Such a choice exists since
otherwise \(D_0\) would preserve the axis of \(E\) and be abelian.
For \(1\leq i,j\leq l\) the \(l^2\) elements
\[
                             E^i w E^j
\]
are distinct and nonidentity. Any coincidence with unequal indices
would make \(w\) conjugate a nonzero power of \(E\) to another nonzero
power, so it would preserve the axis of \(E\) and commute with \(E\).
An identity would make \(w\) a power of \(E\). Their norms are uniformly
bounded since the integer powers of \(p(E)\) lie in a
compact subgroup. Their reduced lengths are \(O(l)\).
Grouping and adjoining the same auxiliary words as before yields a
set \(\mathcal C\) of size \(N\) at least a positive constant times \(l\).
Its words have one length \(a\), ends \(\alpha,\beta\), cost at most
\(n=2l\), and norm at most a fixed \(K\), independent of \(l\).
Increase \(K\) once so that
\[
                         K\geq 4\|dz\|\,\|zd\|.
\]
No claim is made that the free letters in these words individually
have small cost.

\smallskip
\noindent\emph{Counting pairs and increasing the ratio.}
For \(T\geq1\) the real matrices of norm at most \(T\) can be partitioned
into at most \(C_0 T^2\) classes, with \(C_0\) absolute, so that
\(\|Y^{-1}X\|\leq4\) in each class. In a dyadic range \([r,2r)\) for
the norm, subdivide the expanding output singular line into angular
intervals of width at most \(1/(4r^2)\), using \(O(r^2)\) intervals.
Choose any such line if the norm is one. For two matrices of norms
\(u,v\) whose output lines make angle \(\theta\), the singular value
decompositions reduce their quotient, up to outer rotations and
sign, to
\[
 \begin{pmatrix}
   (u/v)\cos\theta & -(uv)^{-1}\sin\theta\\
   uv\sin\theta & (v/u)\cos\theta
 \end{pmatrix}.
\]
The diagonal part has norm at most \(2\) and the off-diagonal part at
most \(4r^2|\sin\theta|\leq1\). Summing the dyadic bounds proves the
claim, also in the projective group.

Fix the positive constants
\[
 \rho=\frac1{4\log R},\qquad
 \Delta=\log(P/R),\qquad \eta=\frac{\rho\Delta}{4}.
\]
Choose \(\mathcal C\) large enough that
\[
 \tfrac12\log N>2\log K,\qquad
 \rho\Delta\log N>2\log K.
\]
For large \(m\) put \(\ell=\lfloor \rho m\log N\rfloor\geq1\).
Consider pairs \((u,h)\in\mathcal C^m\times\mathcal D^\ell\).
All concatenations are reduced and the fixed lengths allow us to
recover the factors. Applying Cauchy--Schwarz to the classes of
\(p(uh)\), the number of ordered pairs \((u,h),(v,k)\) in the same
class is at least
\[
 \frac{N^{2m}P^{2\ell}}{C_0 K^{2m} R^{2\ell}} .
\]
At most \(N^m P^{2\ell}\) have \(u=v\). Since \(R^{2\ell}\leq N^{m/2}\)
and \(N^{1/2}>K^2\), at least half the displayed lower bound remains
for sufficiently large \(m\).

Keep the most frequent length \(b<ma\) of the longest common letter
prefix of \(u,v\), losing at most a factor \(ma\), and put
\(j=\lfloor b/a\rfloor<m\). After deleting the common prefix write the
two remainders as \(u_*,v_*\). Then
\[
 Y=k^{-1}v^{-1}uh=k^{-1}v_*^{-1}u_*h
\]
is reduced in the expression on the right. The remainders are
nonempty, start with different letters and have the same length.
At the two outer junctions there is no cancellation because
\(\alpha\ne\beta^{-1}\). We recover \(k,h,v_*,u_*\) by reading
\(\ell e_0\) letters at each end of \(Y\) and bisecting what remains.
The common prefix has at most \(N^{j+1}\)
possibilities since the first \(j+1\) factors of \(u\) determine it.
For the cost bound, cancel only the \(j\) complete common factors
in \(v^{-1}u\). This gives the bound \(n'=2(m-j)n\) without charging
a partial word.

The word \(Y\) starts with \(\beta^{-1}\) and ends with \(\beta\).
Consequently \(dz\,Y\,zd\) is reduced, has the desired ends
\(\alpha,\beta\), and has norm at most \(K\) and cost at most \(n'\).
Its length is fixed since \(b\) is fixed. The set of these words has
size \(N'\) with
\begin{equation}\label{ng:amplification}
 \log N'\geq (2m-j-1)\log N+2\ell\Delta
                   -2m\log K-\log(2C_0ma).
\end{equation}
Here \(N,a\) are fixed before choosing \(m\). We have
\(2\ell\Delta-2m\log K\geq \rho\Delta m\log N-2\Delta\).
For sufficiently large \(m\) the floor error and the logarithmic losses
in \eqref{ng:amplification} are absorbed by
\(\frac12\rho\Delta m\log N\). Thus
\[
 \log N'\geq \bigl(2(m-j)+\tfrac12\rho\Delta m\bigr)\log N,
 \qquad
 \frac{\log N'}{n'}\geq(1+\eta)\frac{\log N}{n}.
\]
In particular \(N'\) satisfies the two strict inequalities required of
\(N\). Iteration keeps \(K,\eta\) fixed and makes the ratio unbounded,
contradicting \eqref{ng:capacity}.
\end{proof}

\subsection{Producing integral elements by growth}

The following criterion gives one way to obtain the finite set in
Lemma~\ref{ng:table}. In the application to normal subgroups we will
also give a direct construction inside a commutator subgroup.

\begin{proposition}\label{ng:growth}
Suppose \(D\leq\Lambda\) consists of integral elements and
\[
 \limsup_{T\to\infty}
 \frac{\log\#\{h\in D:\|h\|\leq T\}}{2\log T}>\frac12.
\]
Then \(D\) contains a finite set satisfying the conditions on
\(\mathcal D_0\) in Lemma~\ref{ng:table}. If \(\Lambda\)
also contains an element with infinite-order elliptic real projection,
it contains a finitely generated subgroup that is not virtually free.
\end{proposition}

\begin{proof}
The real projection of \(D\) is discrete with finite kernel, by
compactness of \(V\) and discreteness of \(\Lambda\). It fixes no common
point of the real projective line. Indeed, otherwise it could be
conjugated into the upper triangular group, changing norms by bounded
factors. If one element has a diagonal entry of modulus different
from one, conjugation by suitable powers of this element contracts
every upper unipotent to the identity. Discreteness excludes nontrivial
upper unipotents, hence also nontrivial commutators. The resulting
abelian group is simultaneously diagonalizable and has \(O(1+\log T)\)
elements of norm at most \(T\). Otherwise the projected group consists
of translations up to sign and has \(O(T)\) such elements. Both
bounds contradict the hypothesis.

For some \(\epsilon>0\) and arbitrarily large dyadic \(R\), the shell
\(R\leq\|h\|<2R\) contains at least \(R^{1+\epsilon}\) elements of \(D\),
as follows by summing the shell bounds. For each \(h\) let \(x_h\) be
its expanding output singular line and \(y_h\) its contracting input
singular line. For any pair \(x,y\) of lines, there exists \(k\in D\)
such that \(p(k)x\ne y\). Choose a closed projective interval \(J\)
containing \(p(k)x\) in its interior and missing \(y\). Both conditions
hold with a positive distance margin on a neighborhood of \((x,y)\).
By compactness, finitely many choices of \(k,J\) suffice, with a common
positive margin. In each chosen shell retain a fixed positive
fraction of the elements for which the same choice works.

For these elements, \(p(kh)J\) lies within angular distance \(O(R^{-2})\)
of \(p(k)x_h\). Indeed the expanding input component of each unit
representative of a line in \(J\) is bounded away from zero, and the
ratio of the two singular values of \(p(h)\) is at least \(R^2\).
The projective maps for the finitely many \(p(k)^{\pm1}\) are uniformly
Lipschitz. Thus \(p(kh)J\subset J\) for large \(R\). If two such images
intersect, the angle between \(x_h,x_{h'}\) is \(O(R^{-2})\), so the
singular value calculation above gives \(\|h^{-1}h'\|=O(1)\).
The element \(h^{-1}h'\) is integral. By discreteness, for each \(h\)
there are only boundedly many possible \(h'\). Greedy selection now
gives at least a positive constant times \(R^{1+\epsilon}\) mutually
disjoint images. The corresponding \(kh\) have norms \(O(R)\). Products
of any fixed length are distinct by applying them to \(J\) and
cancelling any common initial factors. One sufficiently large shell
therefore gives the required set.
\end{proof}

\subsection{The normal subgroup theorem in a product}

\begin{theorem}\label{ng:product}
Suppose \(p(\Lambda)\) is dense in \(S\) and there exists \(B\in\Lambda\)
such that \(p(B)\) is parabolic and \(\langle p_f(B)\rangle\) has compact
closure. Every normal subgroup \(N\lhd\Lambda\) with nontrivial image
in \(\mathrm{PSL}_2(\R)\) contains a finitely generated subgroup whose
real projection is dense in \(S\) and which is not virtually free.
\end{theorem}

\begin{proof}
We first record an elementary density argument. A closed subgroup
of \(S\) containing an infinite-order elliptic element contains a
conjugate of the full rotation group. If it also contains an element
outside that compact group, it equals \(S\). To see this, conjugate the
rotation group to the standard one and use singular value decomposition
to obtain \(D(v)=\operatorname{diag}(v,v^{-1})\) with \(v>1\). As a
rotation \(k\) varies from the identity to a quarter turn, the norm of
\(D(v)kD(v)\) varies continuously from \(v^2\) to \(1\). Removing the
outer rotations supplies all \(D(w)\) for \(1\leq w\leq v^2\). Powers and
inverses supply the entire positive diagonal group. Another singular
value decomposition proves the assertion.

\smallskip
\noindent\emph{A dense subgroup with commutator subgroup in \(N\).}
Replace \(B\) by \(B^2\) to ensure trace \(2\) in the special linear case.
Conjugating the real factor and taking the inverse if needed, we may
assume \(p(B)\) is represented by \(U(1)\). Take \(h\in N\) with nontrivial
projective real image. After conjugating \(h\) by a member of \(\Lambda\)
we may arrange that a representative
\[
                  H=\begin{pmatrix}a&b\\c&d\end{pmatrix}
                  \quad\text{of }p(h)
                  \qquad\text{satisfies}\qquad 0<|c|<1.
\]
Indeed, a real conjugation first moves a line not fixed by \(p(h)\)
to infinity. A positive diagonal conjugation then makes the nonzero
lower left entry as small as desired. Density realizes the resulting
open condition by conjugation in \(\Lambda\).

Set \(C=hBh^{-1}\), \(J=\langle B,C\rangle\) and \(r=c^2\).
The images of \(B,C\) in \(\Lambda/N\) agree, so \([J,J]\leq N\).
Conjugating the real factor by \(U(-a/c)\) leaves \(U(1)\) unchanged
and takes \(p(C)\) to the class of \(L(-r)\). Thus \(0<r<1\) and the
matrices representing \(BC\) and \(B^2C\) have traces \(2-r\) and
\(2-2r\). Both are elliptic. If both had finite order, \(r\) would be
an algebraic integer and every conjugate \(r'\) would satisfy
\(0\leq r'\leq2\), since the conjugates of the traces are sums of
a root of unity and its inverse. No conjugate could equal either
rational endpoint. Then the nonzero algebraic integer \(1-r\) would
have every conjugate of modulus less than one, contradicting its
nonzero integral norm. Hence at least one of these elliptics has
infinite order. The preceding density argument applies to \(p(J)\)
since it contains a parabolic element.

The group \(S\) is perfect. For example, every upper or lower unipotent
is a commutator with a suitable positive diagonal matrix, and these
unipotents generate \(S\). Continuity of commutators shows that
\(p([J,J])\) is dense. It contains an infinite-order elliptic element.
To justify the order assertion, use representatives of words in
\(U(1),L(-r)\), whose traces lie in \(\Z[r]\). In the projective case
a sign change preserves this ring. If \(r\) is transcendental, an
element of \(\Z[r]\) strictly between \(0\) and \(1\) is transcendental.
If \(r\) is algebraic, all traces of finite-order elements are
algebraic integers of degree at most \([\Q(r):\Q]\), with conjugates
of modulus at most \(2\). There are only finitely many such numbers
by bounding the coefficients of their monic minimal polynomials.
Density supplies the desired element \(E\in[J,J]\) in either case.

\smallskip
\noindent\emph{A finite set in the commutator subgroup.}
The cyclic groups generated by \(p_f(B),p_f(C)\) have compact closure.
Each closure meets the open subgroup \(V\) in a finite-index subgroup.
We may therefore choose positive \(m,n\) such that \(X=C^m\) and
\(Y=B^n\) are integral and \(mnr>4\). A real diagonal conjugation turns
their representatives into \(L(-mnr),U(1)\). These freely generate by
ping-pong on the projective line. Every nonzero power of \(U(1)\)
takes \(|x|<1/2\) into \(|x|>1/2\), where the latter set includes
infinity. Every nonzero power of \(L(-mnr)\) reverses this inclusion,
as is seen in the coordinate \(1/x\).

For \(i\geq1\) bound both \(\|XY^i\|\) and \(\|X^{-1}Y^{-i}\|\) by
\(r_i=C_1(1+i)>1\), using the linear growth of the entries of
powers of a unipotent. Fix \(M\) so large that
\(\omega=\sum_{i=1}^M r_i^{-1}>1\). Give a length \(l\) sequence
\(u\in\{1,\ldots,M\}^l\) the weight \(\prod_j r_{u_j}^{-1}\).
The sum of weights is \(\omega^l\). There are at most \((l+1)^M\)
frequency vectors. For large \(l\) one frequency class \(\mathcal T\)
has weight greater than one. Writing \(k_i\) for its common
multiplicities gives
\[
           P=|\mathcal T|>R=\prod_{i=1}^M r_i^{k_i}>1.
\]
For \(u,v\in\mathcal T\) take
\[
 D(u,v)=\left(\prod_{j=1}^l XY^{u_j}\right)
        \left(\prod_{j=1}^l X^{-1}Y^{-v_j}\right).
\]
The total exponents of both \(X\) and \(Y\) vanish, so each \(D(u,v)\)
belongs to \([J,J]\). These elements are integral and have norm at
most \(R^2\). Concatenations are reduced alternating powers of \(X,Y\),
with \(4l\) successive powers per factor. They recover all sequences
\(u,v\) uniquely, since \(X,Y\) freely generate. Thus the set has size
\(P^2>R^2\) and all products of each given length are distinct.

Lemma~\ref{ng:table} gives the required finitely generated subgroup
inside \([J,J]\leq N\). Its real projection contains the infinite-order
elliptic \(p(E)\) and cannot lie in the corresponding rotation group,
since its displayed integral elements have noncommuting real
projections by ping-pong. The density argument finishes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ng:rational}]
For a finite set \(\mathcal P\) of primes the diagonal embedding
\[
 \SL\bigl(\Z[1/p\mid p\in\mathcal P]\bigr)
 \longrightarrow \SL(\R)\times\prod_{p\in\mathcal P}\SL(\Q_p)
\]
has discrete image. Indeed, an element integral at all these finite
places has integer entries, and the integer matrices are discrete in
the real factor. The subgroup \(\prod_{p\in\mathcal P}\SL(\Z_p)\)
is compact and open.

Let \(N\) be a normal subgroup as in the statement. The denominators
in \(\Gamma\) may involve infinitely many primes. To reduce to the
finite case, choose a nonidentity unipotent \(B\in\Gamma\) and
\(h\in N\) as in the proof of Theorem~\ref{ng:product}, so that
\(0<|c|<1\) in the indicated coordinates. This uses only density
and normality. The coordinate changes are made on the projected
matrices, leaving the rational elements unchanged. That proof shows
that \(\langle B,hBh^{-1}\rangle\) is dense in \(\SL(\R)\). Hence so
is \(H=\langle B,h\rangle\). The entries of \(H\) involve only
finitely many denominator primes, so the embedding above applies.
At each finite place the integer powers of \(B\) lie in the compact
set \(\{I+x(B-I):x\in\Z_p\}\), since \((B-I)^2=0\).
Now \(H\cap N\) is normal in \(H\) and contains \(h\).
Theorem~\ref{ng:product} applies.

Finally, \(\Gamma_q=\Gamma_{-q}\), so assume \(0<q<4\). The element
\(L(q)U(-1)\) has trace \(2-q\in(-2,2)\setminus\Z\). A rational trace of
a finite-order matrix must be an integer, so this elliptic element
has infinite order. Together with \(U(1)\) it gives real density by the
argument at the start of the proof of Theorem~\ref{ng:product}.
\end{proof}

\section{Hyperbolic actions and stabilizers of segments}\label{ng:actions}

Throughout this section a hyperbolic space is a geodesic Gromov
hyperbolic space, as in \cite[Section~2.2]{ng:osin}. We do not assume
properness. All actions are by isometries. An element \(h\) is
loxodromic if \(j\mapsto h^j x\) is a quasi-isometric embedding of
\(\Z\) for some, equivalently every, \(x\). It satisfies the weak proper
discontinuity condition (WPD) if for each \(x\) and \(\epsilon>0\)
there exists \(n\geq1\) for which the set
\[
 \{g:d(x,gx)\leq\epsilon,\ d(h^nx,gh^nx)\leq\epsilon\}
\]
is finite. An action is acylindrical if for every \(\epsilon>0\)
there are \(R,N\) such that for all \(x,y\) at distance at least \(R\),
at most \(N\) elements move both points by at most \(\epsilon\).
In particular, loxodromic elements of acylindrical actions satisfy WPD.

\begin{theorem}\label{ng:no-wpd}
Let \(\Lambda\) satisfy the hypotheses of Theorem~\ref{ng:product},
or let \(\Lambda\leq\SL(\Q)\) be dense in \(\SL(\R)\) and contain
a nonidentity unipotent. Every acylindrical action of \(\Lambda\) on a
hyperbolic space has bounded orbits. For every action of \(\Lambda\) on
a hyperbolic space, there is no loxodromic WPD element.
\end{theorem}

\begin{proof}
Let \(\pi_\infty\) denote the real projection followed by passage to
\(\mathrm{PSL}_2(\R)\). For a rational matrix group take the natural
projective map. Suppose first that \(h\) is a loxodromic WPD element
and \(\pi_\infty(h)\) has infinite order. By
Dahmani--Guirardel--Osin \cite[Theorem~8.7(a)]{ng:dgo}, some positive
power of \(h\) has free normal closure. Its projective real image is
nontrivial, contradicting Theorem~\ref{ng:product} or
Theorem~\ref{ng:rational}, since subgroups of free groups are free.
This already handles every loxodromic WPD element of the rational
matrix group, where the projective map has finite kernel.

In the product case suppose an acylindrical action has unbounded
orbits. By \cite[Theorem~1.1]{ng:osin} there exists a loxodromic
element \(h\). We need only consider the possibility that
\(\pi_\infty(h)\) has finite order \(d_0\). Write \(h^+,h^-\) for its
attracting and repelling points on the boundary of the action space.
Take \(B\) as in Theorem~\ref{ng:product}. For some \(r\in\{1,2\}\)
we have \(B^r h^+\ne h^-\), since the equalities
\(B h^+=h^-=B^2 h^+\) would imply \(B h^+=B h^-\). Along positive
multiples \(n\) of \(d_0\) put
\(k_n=h^nB^r\). Then
\[
               k_n x\longrightarrow h^+,\qquad
               k_n^{-1}x\longrightarrow B^{-r}h^-\ne h^+ .
\]
The first limit follows since \(d(k_n x,h^n x)=d(B^r x,x)\).
Consequently \(d(x,k_n x)\to\infty\), whereas the Gromov products
\((k_n x,k_n^{-1}x)_x\) stay bounded. Indeed, a subsequence along
which the products tended to infinity would give the same boundary
point for both sequences by the Gromov product inequality.

For completeness, write \(\delta\) for a constant in the inequality
\((u,w)_o\geq\min\{(u,v)_o,(v,w)_o\}-\delta\). If an isometry \(k\)
satisfies
\[
            L=d(x,kx)>2A+2\delta,\qquad A=(kx,k^{-1}x)_x,
\]
then it is loxodromic. With \(x_j=k^jx\), induction gives
\((x_0,x_{j+1})_{x_j}\leq A+\delta\) for \(j\geq1\). The first term
is \(A\). For \(j\geq2\) the preceding bound gives
\[
 (x_{j-1},x_0)_{x_j}
     =L-(x_j,x_0)_{x_{j-1}}\geq L-A-\delta>A+\delta .
\]
Since \((x_{j-1},x_{j+1})_{x_j}=A\), the Gromov product inequality
gives the induction step. Thus \(d(x_0,x_j)\) grows by at least
\(L-2A-2\delta>0\) at each step. The upper bound is linear by the
triangle inequality, and translation by \(k\) gives the estimates for
all pairs of indices. Applying this criterion to \(k_n\) shows that it
is loxodromic for large \(n\). It satisfies WPD by acylindricity, and
\(\pi_\infty(k_n)=\pi_\infty(B)^r\) has infinite order. This
contradicts the first paragraph.

Finally \(\Lambda\) is not virtually cyclic. Otherwise the closure of
the projective image of a finite-index cyclic subgroup would be an
abelian closed subgroup of finite index in the connected group
\(\mathrm{PSL}_2(\R)\). A closed subgroup of finite index is open, so
this is impossible. By the equivalence of (AH2) and (AH3) in
\cite[Theorem~1.2]{ng:osin}, a loxodromic WPD element for any action
would yield a non-elementary acylindrical action. The boundedness just
proved rules this out.
\end{proof}

\begin{theorem}\label{ng:segments}
Let \(\Gamma\leq\SL(\Q)\) be dense in \(\SL(\R)\) and contain a
nonidentity unipotent. Suppose \(\Gamma\) acts minimally on a simplicial tree \(T\)
with at least three vertices and fixes no end of \(T\). The pointwise
stabilizer of every finite segment with vertex endpoints is Zariski
dense in \(\SL(\C)\). The endpoints may coincide.
\end{theorem}

\begin{proof}
By \cite[Lemma~4.5]{ng:mo}, each such segment lies on the axis of
some loxodromic element. If its pointwise stabilizer were finite,
that element would satisfy WPD by \cite[Corollary~4.3]{ng:mo},
contrary to Theorem~\ref{ng:no-wpd}.

For a segment \(I\) let \(M_I\) be the identity component of the complex
Zariski closure of its pointwise stabilizer. Choose \(I\) with
\(\dim M_I\) minimal and put \(M=M_I\). We have \(\dim M>0\) since a
zero-dimensional algebraic group is finite. For every segment \(J\)
containing \(I\), the inclusion \(M_J\subseteq M\) is an equality by
minimal dimension and connectedness. As \(M_{gI}=gMg^{-1}\),
we obtain
\begin{equation}\label{ng:collinear}
      gMg^{-1}=M
 \quad\text{whenever a single segment contains both }I\text{ and }gI.
\end{equation}

Choose a loxodromic element \(a\) whose axis contains \(I\).
Then \(a\) normalizes \(M\) by \eqref{ng:collinear}. Let \(g\in\Gamma\)
satisfy \(ga^+\ne a^-\). For all sufficiently large \(n\) the element
\(b_n=a^nga^n\) is loxodromic with axis containing \(I\). To verify
this, take a vertex \(o\in I\). The paths \([o,ga^no]\) share only a
bounded initial segment with the ray from \(o\) to \(a^-\) because
\(ga^no\) tends to the different end \(ga^+\). The segment from
\(a^{-n}o\) to \(ga^no\) therefore follows the positive direction of
the axis of \(a\) for a length tending to infinity. Translating by
\(a^n\) shows that \([o,b_no]\) starts along the positive ray for
arbitrarily long distances. Since \(g^{-1}a^-\ne a^+\), the same
argument for \(b_n^{-1}\) gives long initial segments along the
negative ray. The two paths concatenate without backtracking at \(o\).
Their translates by the powers of \(b_n\) give a line on which \(b_n\)
translates, containing all of \(I\) for large \(n\). Hence \(b_n\)
normalizes \(M\) by \eqref{ng:collinear}. Since \(a\) does as well, so
does \(g\).

If \(ga^+=a^-\) and some \(k\in\Gamma\) sends \(a^+\) outside
\(\{a^+,a^-\}\), apply the preceding argument to \(k\) and \(gk\).
Both normalize \(M\), and hence so does \(g\). If there is no such \(k\),
the orbit of \(a^+\) is precisely the pair \(\{a^+,a^-\}\). Its line is
invariant and therefore equals \(T\) by minimality. In that case
\eqref{ng:collinear} applies to every \(g\) directly.

The normalizer of the algebraic subgroup \(M\) is Zariski closed.
Density of \(\Gamma\) in \(\SL(\R)\) implies its Zariski density in
\(\SL(\C)\), since its complex Zariski closure contains both real
unipotent root groups and hence both complex root groups.
Consequently \(M\) is normal in \(\SL(\C)\). Its Lie algebra is a
nonzero ideal of \(\mathfrak{sl}_2(\C)\), which is simple. Thus
\(M=\SL(\C)\), and the minimal choice of dimension proves the
assertion for every segment.
\end{proof}

\section{Unipotent elements in quotients}\label{ng:quotients}

The argument for normal subgroups above is independent of the
rational relation theorem. In this section we use precisely the
following consequence of Corollary~\ref{rel:rational}, also given in
\cite{wang}. For \(q\in\Q\) with \(0<|q|<4\), the matrices \(U(1),L(q)\)
satisfy a nontrivial relation.

\begin{proposition}\label{ng:pairs}
Let \(\Gamma\leq\SL(\Q)\) be dense in \(\SL(\R)\) and let
\(\pi:\Gamma\twoheadrightarrow Q\) be a quotient with kernel not
contained in \(\{\pm I\}\). If \(b\in\Gamma\) is unipotent and \(x=\pi(b)\),
then for every \(y\in Q\) and all nonzero integers \(m,n\), the pair
\[
                           x^m,\qquad yx^ny^{-1}
\]
does not freely generate a free group of rank two. In particular
\(x,y\) do not freely generate.
\end{proposition}

\begin{proof}
The real closure of \(\ker\pi\) is a closed normal subgroup of \(\SL(\R)\)
by density of \(\Gamma\). If its Lie algebra were zero, the subgroup
would be discrete. Connectedness of \(\SL(\R)\) would then make the
conjugacy class of each of its elements a singleton. This contradicts
the hypothesis on the kernel. Simplicity of \(\mathfrak{sl}_2(\R)\)
now gives a full Lie algebra and hence the whole real group.
Every fiber of \(\pi\) is therefore dense in \(\SL(\R)\).

We may assume \(b\ne I\). Conjugate by a rational change of basis
so that \(b=U(1)\), using a basis \(((b-I)v,v)\) with \((b-I)v\ne0\).
Take a lift \(g=\left(\begin{smallmatrix}a&b'\\c&d\end{smallmatrix}\right)\)
of \(y\) for which
\[
                         0<|c|<2/\sqrt{|mn|}.
\]
This is possible by the density of the fiber. Conjugation by
\(U(-a/c)\) sends \(b^m,gb^ng^{-1}\) to \(U(m),L(-nc^2)\).
Further conjugation by \(\operatorname{diag}(1/m,1)\) gives
\(U(1),L(-mnc^2)\). The parameter is rational, nonzero and of
absolute value less than four. The relation theorem supplies a
nontrivial word in the two matrices that evaluates to the identity.
It remains a relation after undoing conjugation and applying \(\pi\).
Finally, if \(x,y\) freely generated, so would \(x,yxy^{-1}\), as can be
seen by reducing alternating products of nonzero powers in the free
basis \(x,y\). This contradicts the case \(m=n=1\).
\end{proof}

We use two elementary facts about free groups. A subgroup of a free
group is free, as seen from its free action on the Cayley tree.
A generating \(j\)-tuple in a free group of finite rank \(j\) is a free
basis. For the latter fact one needs that a surjective endomorphism
of a finite-rank free group is injective. To recall the argument,
a nontrivial reduced word can be detected in a finite permutation
group. Label a finite path with that word, using a separate vertex
at every step and reversing the arrow for an inverse letter.
For each generator the arrows give a partial injection because the
word is reduced. Extend each partial injection to a permutation.
With right actions the word takes the initial vertex to the distinct
terminal vertex. Now precomposition by a surjective endomorphism
is injective on the finite set of homomorphisms to each fixed finite
group, hence surjective there. Every such homomorphism therefore
kills the kernel of the endomorphism, proving the assertion.

\begin{theorem}\label{ng:torsion}
Let \(\Gamma\leq\SL(\Q)\) be dense in \(\SL(\R)\) and contain a
nonidentity unipotent. If \(\pi:\Gamma\twoheadrightarrow Q\) and \(Q\) is
acylindrically hyperbolic, then the image of every unipotent
element of \(\Gamma\) has finite order.
\end{theorem}

\begin{proof}
Choose a non-elementary acylindrical action of \(Q\) on a hyperbolic
space. If the kernel of \(\pi\) were central, it would be finite since
\(\Gamma\) is dense in \(\SL(\R)\). The action pulled back to \(\Gamma\) would
still be acylindrical, with the bound on the number of elements
multiplied by the kernel size. Its unbounded orbits would contradict
Theorem~\ref{ng:no-wpd}. Hence Proposition~\ref{ng:pairs} applies.

Write \(x=\pi(b)\) for \(b\) unipotent and suppose \(x\) has infinite
order. By \cite[Theorem~1.1 and the observation following it]{ng:osin},
\(x\) is either loxodromic or elliptic, the latter meaning that its
cyclic orbits are bounded. For a loxodromic element \(a\) write \(E(a)\)
for the unique maximal virtually cyclic subgroup containing it.
By \cite[Lemma~6.5]{ng:dgo} it consists of elements preserving the
finite Hausdorff distance class of a quasi-geodesic axis of \(a\).

Suppose first that \(x\) is loxodromic. Choose \(y\notin E(x)\), which is
possible since \(Q\) is not virtually cyclic. By
\cite[Theorem~8.7]{ng:dgo}, choose \(m>0\) such that the normal closure
of \(x^m\) is free. In this free group \(x^m\) and \(yx^my^{-1}\) cannot
commute. Otherwise the two nontrivial elements would be powers of
a common element, since the stabilizer of a translation axis in a
free action on a simplicial tree is cyclic. Thus a nonzero power of
\(x\) would equal a conjugate by \(y\) of another nonzero power of \(x\).
The two cyclic orbits of \(x\) and \(yxy^{-1}\) through a chosen
basepoint are then at finite Hausdorff distance, since each is a finite
Hausdorff distance from the orbit of that common power. This forces
\(y\in E(x)\). The two noncommuting elements generate
a free group of rank two and hence freely generate it. This contradicts
Proposition~\ref{ng:pairs}.

Suppose now that \(x\) is elliptic. Fix a loxodromic element \(h\) of
\(Q\), which exists by \cite[Theorem~1.1]{ng:osin}. We can choose
\(m>0\) such that \(C=\langle h^m\rangle\) is normal of finite index
in \(E(h)\) and its normal closure \(K\) in \(Q\) has both of the following
properties.
\begin{enumerate}
\item Every nonidentity element of \(K\) is loxodromic for the chosen
action.
\item There is a left transversal \(T\) of \(E(h)K\) in \(Q\) such that
\begin{equation}\label{ng:cl}
                    K=\mathop{*}_{t\in T} tCt^{-1}.
\end{equation}
\end{enumerate}
Indeed, the first property holds for some exponent by
\cite[Theorem~8.7]{ng:dgo} and persists for its multiples by containment
of normal closures. The second holds for every sufficiently deep
normal subgroup of \(E(h)\) by the Cohen--Lyndon theorem of Sun
\cite[Definition~2.2 and Corollary~2.7]{ng:sun}. This means that
the subgroup must avoid a fixed finite subset of \(E(h)\setminus\{1\}\).
Take the core of \(\langle h\rangle\) in \(E(h)\), an infinite cyclic
subgroup of finite index. Its characteristic power subgroups are
normal in \(E(h)\), and taking a sufficiently large multiple of the
first exponent inside the core meets both requirements.

No nonzero power of \(x\) belongs to \(K\), since it would be a
nonidentity elliptic element there. Hence \(xK\) has infinite order
in \(Q/K\). Since \(E(h)K/K\) is finite, the cosets \(x^i E(h)K\) for
\(i\in\Z\) are pairwise distinct. Put
\[
                            h_i=x^i h^m x^{-i}.
\]
In the abelianization of the free product \eqref{ng:cl}, the elements
\(h_i\) map to signed basis vectors in distinct summands. Indeed, write
\(x^i=kte\) with \(k\in K\), \(t\in T\) and \(e\in E(h)\), using the
normality of \(K\) to move its factor to the left. Conjugation by \(e\)
acts by a sign on \(C\), and conjugation by \(k\) acts trivially on the
abelianization of \(K\).

Every \(j\) distinct elements among the \(h_i\) therefore generate a
subgroup of rank at least \(j\) by their abelianized images. This
subgroup is free, of rank at most \(j\), so these \(j\) elements freely
generate it. It follows that \(x,h^m\) freely generate. In detail, a
putative nonempty reduced relation must have total \(x\)-exponent zero
by reduction modulo \(K\). It must contain \(h^m\) or its inverse.
Moving all powers of \(x\) to the right rewrites it as a product of
nonzero powers of the \(h_i\), with adjacent indices different because
successive \(h^m\)-syllables were separated by nonzero powers of \(x\).
This contradicts freeness of the finite subfamily involved.
Proposition~\ref{ng:pairs} excludes the resulting free pair \(x,h^m\).
\end{proof}

\begin{remark}
For \(\Gamma_q\) with \(q\in\Q\setminus\Z\) and \(|q|<4\),
Theorem~\ref{ng:torsion} forces both specified generators to have
finite order in any acylindrically hyperbolic quotient. The conclusion
alone does not exclude such quotients, since a free product of two
finite cyclic groups of order at least three is itself acylindrically
hyperbolic.
\end{remark}

\articlechecks{Lean proves the relative growth estimate in
\code{LU.Relative.eventual\_growth} and its three rational consequences.
For the trace test and deformation see \code{Audit.oneParabolic} and
\code{Audit.yaari}. The discreteness implications and trace gap are
\code{Audit.discreteFree}, \code{Audit.discreteVirtuallyFree} and
\code{Audit.cuspGap}. The converse implications, finite indices,
determinant of negative sign and results on normal subgroups and
actions have written proofs.}
\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\markboth{References}{}
\begingroup
\small
\setlength{\parskip}{1pt}

\endgroup
\end{document}